\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.08in,vmargin=1.065in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,tikz,flafter}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{RGB}{26,61,99}
\definecolor{sea}{RGB}{0,100,91}
\definecolor{rust}{RGB}{154,61,24}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,
  bookmarksnumbered,pdfauthor={Xuyang Peng},
  pdftitle={Amenable groups are good in four-dimensional topology}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathcal D}
\newcommand{\grp}{\Gamma}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\addr}{\mathcal A}
\newcommand{\lift}[1]{\widehat{#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\title{\vspace{-1.6em}Amenable groups are good in four-dimensional topology}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Every amenable group is good in the sense of Freedman--Quinn.
Thus the topological disc embedding theorem applies to all amenable
fundamental groups. We prove the $\pi_1$-null disc lemma directly at
height $3/2$. The key is to retain the finite graph of all cap
intersections in the Krushkal--Quinn construction. Either one can
choose mutually disjoint caps, one in each branch, or there is a
walk with label product one that changes caps at every turn.
Its length is bounded by the size of a F\o lner set chosen before
grope splitting. To prove the alternative we lift the graph over
this set and count how often a cap begins a longest walk.
Tracking the individual double point preimages through successive
splittings allows one walk to guide the simultaneous transfer of
all intersections created in a contraction.
\end{abstract}

\section{Introduction}\label{sec:intro}

The fundamental group enters four-dimensional disc embedding through
a problem about immersed discs. The attaching circle of a disc-like
capped grope of height $3/2$ already bounds an immersed disc in its
thickening. Go out to a double point on one sheet and return on the
other. Can we choose the disc with its prescribed boundary framing
so that every such loop maps trivially to a given group? A group
for which this can always be done is called \emph{good}.

\begin{theorem}\label{thm:main}
Every amenable group is good. More precisely, let $G^c$ be a
height-$3/2$ disc-like capped grope, regarded as a four-dimensional
thickening, and let
\[
                 \phi\colon\pi_1(G^c,*)\longrightarrow\grp
\]
be any homomorphism to a discrete amenable group. There is a proper
smooth generic immersion $D^2\looparrowright G^c$ whose framed boundary
agrees with the attaching region of $G^c$ and whose double point
loops all lie in $\ker\phi$.
\end{theorem}

This answers the question on amenable groups in the K3 problem list
\cite[Problem~4.46, item~(8)]{K3}. We use the capped grope definition
of goodness in \cite[Definition~3.2]{PRT}. No finite generation or growth
assumption is made. All the work takes place inside the given thickening.
The topological disc embedding theorem, four-dimensional topological
surgery and the five-dimensional topological $s$-cobordism theorem
now apply with amenable fundamental group. We give precise
consequences in \sect{sec:consequences}.

\subsection{The group problem}

The elementary amenable case goes back to Freedman
\cite[p.~649]{Fr} and Freedman--Quinn \cite[\S2.9, p.~44]{FQ}. Freedman--Teichner
\cite[Theorem~0.1]{FT} proved goodness for groups of subexponential
growth. Krushkal--Quinn \cite{KQ} gave a different proof, with a
correction to the first proof by Freedman--Teichner in the appendix.
Together with closure under subgroups, quotients, extensions and
directed colimits \cite[Lemma~1.2]{FT}, \cite[\S1]{PRT}, this gives
the class of subexponentially amenable groups.

After splitting and elementary contractions, each remaining handle
of the base surface carries a branch with at least three caps.
Contracting across any one of them removes the handle. The base
now meets every surviving cap that the chosen cap met. At each encounter we can move the base
sheet on via a \emph{different} cap of the branch just reached.
Group labels multiply along the route. Once the product is one,
the intersections can be pushed down to the base.

This rule suggests a tree. After contracting all branches with
an intersection-free cap, we have at least two ways forward at each step.
For labels in a fixed finite subset of a group of subexponential
growth, the number of leaves eventually exceeds the number of
products from the root. The path between two leaves with the same
product has label one \cite[\S\S3--4]{KQ}. Krushkal \cite{Kr} allows a
sequence of such searches, prescribing a new set of target products
at each stage. He proves goodness for groups of finite collision rank
and gives examples of rank two outside the subexponentially amenable
class, using topological full groups of Sturmian systems
\cite[Theorems~1.1 and~1.2]{Kr}. The one-stage condition is
supramenability \cite[Proposition~6.2]{Kr}.

Even in a solvable group, an arbitrarily deep labelled tree
can have no nonempty geodesic of product one. In the lamplighter group
$(\bigoplus_{\Z}\Z/2)\rtimes\Z$, the two operations \emph{move right}
and \emph{toggle here and move right} generate a free monoid. The
final position gives the length of the word and the lamps give its
bits. Label the three edges out of the root by the words $00,01,1$
and each subsequent pair by $0,1$. Read products in traversal order, taking inverses on the way
back. The three initial words form a prefix code, so all products
from the root are distinct. Every geodesic between distinct vertices
therefore has nontrivial product.

\subsection{Keeping the entire intersection graph}

Our starting point is a second way to finish the construction.
If we choose one cap per branch so that no intersection has both
sheets chosen, we can contract \emph{all} branches at once.
Intersections with discarded caps disappear. This can work even
if every cap meets another cap, for instance when the intersections
pair off the caps of two branches in a perfect matching.

The main combinatorial result, Theorem~\ref{thm:alternative}, exploits
the failure of this simultaneous choice. Put a vertex at each branch,
with one port for each cap, and an edge at every cap intersection.
Lift the graph over a finite set $F\subset\grp$, using the edge labels
to change the group coordinate. A walk changing ports at each turn
for $\abs F$ steps must repeat a group coordinate. The intervening
segment has product one, even if its endpoints are different branches.

If all such walks are shorter, mark the first port of a longest
one at each nonisolated lifted vertex. Every lifted edge is marked
at some end. Downstairs choose the least frequently marked port at
each vertex. It receives at most $\abs F/3$ marks. An edge between
two chosen ports would therefore have at most $2\abs F/3$ lifts.
The F\o lner condition gives more.

We fix $F$ using only the original double point labels, then split
to depth $\abs F$ and apply the alternative to the resulting graph.
The geometric issue is that an edge specifies one intersection,
whereas a contraction uses \emph{every} intersection on a cap.
Sections~\ref{sec:model}--\ref{sec:split} prepare all these
intersections to follow the same instructions.
Sections~\ref{sec:turn}--\ref{sec:finish} implement the instructions,
including returns to branches used earlier.

This argument uses amenability directly, with no bound on collision
rank. Whether every good group is amenable is a separate question.
For nonabelian free groups, preprints of OpenAI \cite{OAI} and Goel
\cite{Goel} report obstructions to disc embedding and topological
surgery, respectively.

\section{A finite alternative for labelled graphs}\label{sec:graph}

Let $S=S^{-1}$ be a finite subset of a group $\grp$. A \emph{diagram}
$\D$ is a finite multigraph with the following data. Each vertex $v$
has a finite set $P_v$ of \emph{ports}. Each end of an edge at $v$
is assigned to one port in $P_v$. There is no bound on the number
of ends at a port, which can also be zero. Each oriented edge $e$
has a label $s(e)\in S$, with $s(\bar e)=s(e)^{-1}$ for the reverse
orientation. We distinguish the two ends even for a loop.

A \emph{turning walk} is a nonempty walk that enters and leaves by
different ports at each intermediate vertex. Vertices and edges
may recur. Its label is the product of its edge labels in traversal
order, from left to right. There is no condition between the two
ends of the walk, even if they are at the same vertex.
An \emph{independent choice} selects one port at each vertex so that
no edge has both ends selected.

\begin{theorem}[Finite alternative]\label{thm:alternative}
Let $F\subset\grp$ be finite and nonempty, and suppose that
\begin{equation}\label{eq:overlap}
     F_s=\{a\in F:as\in F\}, \qquad
     \abs{F_s}>\tfrac23\abs F \quad(s\in S).
\end{equation}
Every diagram with labels in $S$ and at least three ports at every
vertex has an independent choice or a turning walk of length at most
$\abs F$ with label $1$.
\end{theorem}

\begin{proof}
Form a graph $\D_F$ on $V(\D)\times F$ with the same ports at
$(v,a)$ as at $v$. Orient each edge once for the construction. For
an edge $e$ from port $p$ at $u$ to port $q$ at $v$ with label $s$,
put in one edge
\begin{equation}\label{eq:lift}
              (u,a)_{p}\ \longrightarrow\ (v,as)_{q}
              \qquad(a\in F_s).
\end{equation}
Allow traversal in both directions. Right multiplication by $s$ is
injective, so each end of the original edge occurs at most once
over any one group coordinate.

Write $N=\abs F$. If there is a turning walk of length $N$ in $\D_F$,
its group coordinates $a_0,\ldots,a_N$ satisfy $a_i=a_j$ for some
$i<j$. The intervening segment projects to a turning walk in $\D$,
and its label is $a_i^{-1}a_j=1$. This is where the bound is made
independent of $\abs{V(\D)}$.

Otherwise all turning walks in $\D_F$ have length less than $N$.
For each lifted vertex $U$ let $h(U)$ be the greatest length of
one starting at $U$, allowing length zero. If $h(U)>0$, distinguish
the first port of one such longest walk. Leave isolated vertices
unmarked.

\emph{Each lifted edge has a distinguished port at some end.}
Indeed, for an edge from $U$ to $V$ with $h(U)\le h(V)$, the end at
$V$ must be distinguished. If the chosen walk at $V$ started at a
different port, we could prepend the edge to it, obtaining a walk
of length $1+h(V)$ from $U$. Repetitions cause no problem since the
only test for the new turn is at $V$.

For a port $p$ at $v$, let $M_v(p)$ be the set of $a\in F$ at which $p$ is
distinguished at $(v,a)$. These sets are pairwise disjoint as $p$
varies. At each $v$ choose a port $p_v$ minimizing their cardinality.
Then
\[
                \abs{M_v(p_v)}\le \frac{\abs F}{\abs{P_v}}
                                      \le \tfrac13\abs F .
\]
If an edge $u\to v$ of label $s$ joined $p_u$ to $p_v$, applying
the preceding observation to \emph{each} of its lifts would give
\[
                  F_s\subseteq M_u(p_u)\ \cup\ M_v(p_v)s^{-1}.
\]
This contradicts \eqref{eq:overlap}. The chosen ports are independent.
\end{proof}

The count is for one edge at a time. Other edges can use the
same ports with arbitrary multiplicity. Even when $u=v$, the
inclusion follows from \eqref{eq:lift} with the two ends counted
separately.

For a discrete amenable group, the right F\o lner criterion
\cite[Main Theorem, p.~245]{Fol} gives \eqref{eq:overlap} for every
finite $S$, since $\abs{F_s}=\abs{Fs\cap F}$. This is the only
group-theoretic input in the proof. The same $F$ works for every
diagram obtained by deleting branches and for all the diagrams
produced by splitting, once we verify that their labels stay in $S$.

\subsection{Why three ports?}

More generally, for at least $d$ ports per vertex the proof uses
only $\abs{F_s}>2\abs F/d$. The coefficient is optimal as a uniform
sufficient bound for diagrams. A single family explains both this
fact and the need for a third port.

\begin{example}\label{ex:scope}
For $d\ge2$ let $\Gamma_d$ be the free product of $d$ copies of
$\Z/2$, with standard involutions $s_1,\ldots,s_d$. Take $d+1$
vertices, each with ports $1,\ldots,d$. For every pair of vertices
and every $i$, join their $i$-ports by an edge labelled $s_i$.
An independent choice would assign $d+1$ different values from
$\{1,\ldots,d\}$. A turning walk has consecutive labels distinct,
so it spells a nonempty reduced word in the free product.

For $d=2$ this is the infinite dihedral group, which is amenable
since it has a cyclic subgroup of index two. Thus two ports fail
even for amenable labels. For $d\ge3$ take $F$ to be the word ball
of radius $r\ge1$ in the standard generators. The words lost on
multiplying by $s_i$ are precisely those of length $r$ whose last
letter differs from $s_i$. Hence
\[
  \abs F=1+d\sum_{j=0}^{r-1}(d-1)^j,\qquad
  \frac{\abs{F_{s_i}}}{\abs F}
       =1-\frac{(d-1)^r}{\abs F}\longrightarrow\frac{2}{d}.
\]
Every smaller coefficient would allow this diagram for large $r$.
\end{example}

In the application the three ports come from the three caps of a
split branch at height $3/2$.

\section{From capped gropes to diagrams}\label{sec:model}

We recall the geometry in the form we will use. The model, contractions
and transverse spheres are those of Freedman--Quinn
\cite[\S\S2.1--2.6]{FQ} and Krushkal--Quinn
\cite[\S\S1--2]{KQ}. We distinguish the \emph{model}, in which the
sheets have yet to be plumbed, from the fixed four-manifold
$X=G^c$ in which we work throughout the proof.

\subsection{Branches and addresses}

Start with a disc. In the three-dimensional product of the disc with
an interval, replace subdiscs by punctured tori equipped with their
two standard compressing discs. The boundary curves of these discs
on the torus intersect once. The result of several such replacements
is a surface with one boundary component, the \emph{base}, and a
dual pair of discs on each handle. Repeat the construction inside
discs at higher stages. The terminal discs are the \emph{caps}, and
the surface stages constitute the \emph{body}. A disc together with
all the replacements made in it is a disc-like subgrope. A
\emph{branch} consists of the dual pair of subgropes on a single
handle of the base.

The untwisted four-dimensional model thickens a regular neighbourhood
of this complex by another interval. Its attaching region is the solid
torus $\partial D^2\times D^2$ with its product framing. Plumb
finitely many pairs of small product neighbourhoods in the cap
interiors, interchanging tangent and normal discs with the specified
signs. This gives $X$ \cite[pp.~513--514]{FT}. We work in its
standard smooth structure, smoothing corners after each operation
\cite[p.~511, Remark~(i)]{FT}. All product constructions are local
in the sheets and allow either factor identification to reverse
orientation. The two sheets can belong to the same cap. The body is embedded and misses all cap
interiors. The meetings of dual attaching curves are part of the
model and play no role in counting double points.

We call a branch \emph{dyadic} if each surface stage above the base
has genus one. Order the two members of every dual pair by $0,1$.
In a dyadic branch the successive bits on the route from the base to
a cap give its \emph{address}, which specifies it uniquely in that
branch. Write $\addr(B)$ for the set of addresses in $B$. At height
$3/2$, at least one side of each bottom pair carries a further
surface stage. When stages have positive genus, the smallest
dyadic branch has, up to ordering,
\[
                        \addr(B)=\{0,10,11\}.
\]
Thus $\abs{\addr(B)}\ge3$, as observed in \cite[\S4.1]{KQ}.
Further stages on either side are allowed.

Freedman--Quinn also allow a terminal disc to count as a trivial
body stage \cite[\S2.4, pp.~36--37]{FQ}. Its interior is then
embedded and disjoint from the rest of the grope. Count such a
disc above the base as an intersection-free cap. Any dyadic branch
with just two caps at height $3/2$ must then contain one of these
discs and can be contracted across it by \sect{subsec:contract}.

\subsection{Labelling sheets}\label{subsec:labels}

For an ordered pair of sheets at a double point, take a path out
to the point on the first sheet, switch to the second there, and
return on that sheet. On the way out and back use paths in the
unplumbed model, with a common basing path from $*$. Apply $\phi$
to the resulting loop. The answer is independent of the paths in
the model, whose regular neighbourhood is a disc times a disc
\cite[\S\S2.1, 2.4]{FQ}. Reversing the order inverts the label.
Let $S$ be the finite symmetric set of labels of the original cap
double points in both orders.

Here is a way to keep the convention fixed even when the base has
acquired double points. Use the regular covering
\[
                       \lift X\longrightarrow X
           \qquad\text{corresponding to }\ker\phi .
\]
Its deck group is $\Lambda=\operatorname{im}\phi$. In the path
model of the covering we let $b\in\Lambda$ act on the left by
prepending a loop with image $b$. Paths multiply in the order
traversed. The map of the unplumbed model into $X$ has a preferred
lift once the basing is fixed. For a double point with preimages
$z_1,z_2$ the label $s$ in the indicated order is characterized by
\begin{equation}\label{eq:sheets}
                     \lift f(z_1)=s\,\lift f(z_2),
\end{equation}
where $\lift f$ denotes this lift. In fact, if $\alpha_1,\alpha_2$
are the two paths out to the point, then the loop
$\alpha_1\alpha_2^{-1}$ has image $s$ and
$(\alpha_1\alpha_2^{-1})\alpha_2\simeq\alpha_1$ relative to the
endpoints. In particular the two lifts coincide exactly when the
label is one.

We keep a lift of the \emph{parametrizing complex}, with separate
preimages of every accidental double point. The stages are joined
along their actual attaching curves. Thus passages through the
body, the attaching regions and small parallel copies use the
preferred lift until a sheet switch is explicitly made. Later
modifications of the base will extend the lift from its unchanged
part. This lets us apply \eqref{eq:sheets} to base--cap and
base--base intersections as well, always putting the base first at
a base--cap intersection.

For a dyadic grope the \emph{cap diagram} has a vertex for each
branch $B$ and ports $\addr(B)$. A double point of cap interiors
gives an edge with the indicated ports and with label
\eqref{eq:sheets}. Loops include intersections between distinct
caps on a single branch. We record base intersections separately.

The two uses of lifts serve distinct purposes. The finite graph
$\D_F$ tests whether we can find a short walk. For the geometric
construction we work in $X$ and use $\lift X$ to read labels.
Partial products along a walk may lie anywhere in $\Lambda$.

\subsection{The base and its remaining handles}\label{subsec:contract}

\paragraph{Inductive conditions.}
Write $W$ for the current base. Its domain is a connected oriented
surface with one boundary component. The surviving pairs of
attaching curves form a geometric symplectic basis there, one pair
per handle. We keep this description and the following conditions
before and after each total contraction, transfer or push-down.
\begin{enumerate}
\item Near the remaining attaching curves on $W$, the only base
sheet is the original model sheet, with its preferred lift.
The neighbourhoods may shrink from one operation to the next.
\item Away from the prescribed attachments, $W$ misses every body
stage above it. The only accidental intersections are transverse
double points of types base--base, base--cap and cap--cap, all
off the attaching curves.
\item The lift on the parametrizing complex agrees with the fixed
model lift on the remaining branches.
\end{enumerate}
These conditions hold for the split grope. Contraction removes
one basis pair. Transfers and push-downs replace discs away from
the basis curves. A push-down can meet intermediate stages while
in progress.

\paragraph{Contraction.}
Given a dual pair of subgropes $H,H'$ on a surface, discard $H'$,
cut the surface along the attaching circle of $H$, and fill the
two new boundary circles with parallels of $H$. This is contraction
across $H$ \cite[\S1.2]{KQ}. In a dyadic branch, to contract
\emph{across a cap $C$}, always keep the side leading to $C$, in
both copies at every subsequent step \cite[\S2.1]{KQ}. If the
address of $C$ has length $k$, the construction uses $2^k$ parallels
of $C$. The remainder lies near the body stages of this branch.
All other caps of this branch are discarded.

Suppose $W$ misses the cap interiors and $C$ is embedded.
The attaching circle on $W$ is nonseparating, so surgery lowers
the genus by one. Near the circle we use the unchanged model
sheet. Off this neighbourhood, the compact pieces of the stages
and of $C$ used for the surgery are disjoint from $W$, so
sufficiently small parallels miss it as well. The model surgery
is embedded, and in the plumbing charts its only sheets are
disjoint parallels of $C$. Thus no base double points are added.
The new base--cap intersections are parallels of the points of $C$
on surviving caps. Their labels in base-first order are the labels
out of $C$. The lift extends by the preferred lifts of the inserted
pieces along the surgery circles. All remaining attaching regions
and upper body stages are untouched, giving (i)--(iii) again.

\begin{lemma}[Simultaneous contraction]\label{lem:independent}
If $W$ misses all cap interiors, an independent choice in the
cap diagram allows all remaining handles to be removed without new
base double points. The lift agrees with the old lift on the part
of the base retained by the surgeries.
\end{lemma}

\begin{proof}
Each chosen cap is embedded, since a double point on it would give
a loop with both ends selected. Chosen cap interiors are pairwise
disjoint for the same reason. Discard the unused subgropes before
making any of the surgeries. The surgery annuli on different
handles are disjoint, and outside the body model only small
parallels of the chosen caps are needed. The preceding construction
therefore applies simultaneously.
\end{proof}

\section{Splitting to a prescribed depth}\label{sec:split}

Whenever one step reaches several branches, the next exit must
exist in all of them and the corresponding caps must be disjoint.
We prove both facts by tracking ancestors under splitting, refining
the intersection types and collision control of \cite[\S\S2.4--2.6]{KQ}.

\subsection{One round}

We use Krushkal's splitting \cite{Split}, \cite[\S2.3]{KQ}.
Let a stage $A$, possibly a cap, be attached to $L$.
Choose a properly embedded separating arc on $A$ off the higher
attaching curves and double points. In the three-dimensional model
tube $L$ to itself along this arc and retain the two pieces of $A$
outside the tube. Give each piece a parallel of the old dual
subgrope. The attaching region of $X$ stays fixed.

Splitting higher-genus surfaces into punctured tori gives dyadic
branches \cite[Lemma~2.3]{KQ}. Do this first, then contract any
two-cap branches as above. Write $\D_0$ for the resulting diagram.
On each cap choose disjoint splitting arcs separating all double
point preimages individually, including the two preimages of a
self-intersection. Reserve a small disc about each preimage off
the arcs. If a cap is copied before it is cut, carry the arcs and
discs to every copy. Split along the arcs and restore dyadic
branches. This is one round, giving $\D_1$.
Repeat with the preimages in the new diagram to obtain
\[
            \D_N\longrightarrow\D_{N-1}\longrightarrow\cdots
                 \longrightarrow\D_1\longrightarrow\D_0 ,
\]
where arrows indicate descent to the parent.

\begin{lemma}[One round of splitting]\label{lem:round}
Each round is finite. Each new branch has a parent with the same
address set. Every oriented edge has a parent edge with the same
ordered label and the same addresses at the two ends. At each nonempty
port of a new branch, all incident ends descend from a single
end of the preceding diagram.
\end{lemma}

\begin{proof}
Apply \cite[Lemma~2.4]{KQ} with one class for each old preimage.
For dual caps to be divided into $d$ and $e$ pieces, first make
the $d$ pieces with copies of the other cap. Divide each copy
into $e$ pieces, duplicating its dual. This gives $de$ pairs, one
per choice of pieces.

In general work from the leaves towards the base. A punctured
torus above the base acquires a handle for each resulting pair.
Separate its handles by arcs into punctured tori, duplicating
its dual as in the two-cap case. Thus lists of lengths $d$ and $e$
on the two sides of a handle give $de$ handles in its place
\cite[\S2.3]{KQ}. The recursion stops at the base of the finite
tree. Each final branch takes one piece, possibly copied, at each
old address.

Choose plumbing charts afresh at the start of each round. At a
current double point take a product chart in which the reserved
discs are the two coordinate discs. Shrink the regular neighbourhood
of the current unplumbed model so that sheets overlap only over
these charts. Otherwise take distinct preimages with the same
image outside the charts in successively smaller neighbourhoods.
By compactness a subsequence converges to a pair on the spine.
Local injectivity rules out equal limits, and every distinct
pair with the same image maps to the centre of a chart.

Keep the cutting arcs and tubes off these charts. Inside, only
restriction and taking parallels occur. Choose the finitely many
offsets small enough that the new preimages stay in the reserved
discs on the copies. Thus a new cap sees at most one old end,
even when the opposite sheet is duplicated. Each crossing descends
from two opposite ends. The preferred lift restricts to the new
model and the deck transformation in \eqref{eq:sheets} is constant
across the chart. The same reasoning applies in forming $\D_0$.
\end{proof}

Thus all labels stay in $S$. After one round every cap is embedded.
The two ends of any edge have distinct parent ends, so they
cannot lie on the same new cap.

\subsection{All realizations of a list of exits}

Fix a walk from $B$ in $\D_N$ with exits $x_1,\ldots,x_m$,
$m\le N$. A realization of a prefix starts at $B$ and uses
\emph{any} incident edge at each prescribed exit. We include
realizations that do not extend to the whole list.

\begin{proposition}[Common ancestors]\label{prop:common}
After $j$ steps, $0\le j\le m$, all branches reached have a common
ancestor in $\D_{N-j}$. At every step $i$, $1\le i\le m$,
\begin{enumerate}
\item the exit $x_i$ exists in every branch reached after $i-1$
steps, and the distinct caps so specified are embedded and pairwise
disjoint in their interiors,
\item all edges used have the same ordered label $s_i$ and
arrival address $y_i$.
\end{enumerate}
All conclusions persist under deletion of edges and branches,
retaining the surviving address sets.
\end{proposition}

\begin{proof}
At step zero the ancestor is $B$. Suppose the common ancestor
before step $i$ is $A$ in $\D_r$, where $r=N-i+1\ge1$.
The fixed walk shows that $A$, hence each descendant, has address
$x_i$. Since $r\ge1$ this cap of $A$ is embedded. An intersection
between two descendants at $x_i$ would project to a self-intersection
of that cap, proving (i).

Project any edge now used back to $\D_r$. It starts at $x_i$
in $A$. By Lemma~\ref{lem:round} all these initial ends project
one round further to the very same end in $\D_{r-1}$. This
determines an oriented edge there, hence its label, the opposite
address and the opposite branch. The latter is the common ancestor
after step $i$. This proves (ii) and the induction. Deleting edges
or branches only restricts the realizations under consideration.
\end{proof}

Even at the last exit there is one round left to ensure
disjointness (Figure~\ref{fig:parents}). A cap that loses its
last incidence can still serve as an exit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.93cm,font=\small,
  sheet/.style={draw=ink,thick,fill=white,rounded corners=3pt,
     minimum height=6.8mm,minimum width=14mm,inner sep=1pt},
  edge/.style={-Latex,thick,sea,shorten >=1pt,shorten <=1pt},
  parent/.style={-Latex,dashed,draw=ink!65,shorten >=1.5pt},
  tag/.style={fill=white,inner sep=1.4pt,text=sea}]
\foreach \y/\id in {0/N,-2.15/{N-1},-4.1/{N-2}}{
  \node[anchor=east] at (0,\y) {$\D_{\id}$};
}
\draw[ink!18] (.12,.95)--(.12,-4.65);
\node[sheet] (start) at (1.35,0) {$B$};
\node[sheet] (au) at (4.65,.64) {$A_1$};
\node[sheet] (ad) at (4.65,-.64) {$A_2$};
\node[sheet] (cu) at (9.35,.64) {$C_1$};
\node[sheet] (cd) at (9.35,-.64) {$C_2$};
\node[sheet,fill=sea!6] (a) at (4.65,-2.15) {$A$};
\node[sheet] (c1) at (8.25,-2.15) {$C'_2$};
\node[sheet] (c2) at (10.45,-2.15) {$C'_1$};
\node[sheet] (aa) at (4.65,-4.1) {$A'$};
\node[sheet,fill=sea!6] (cc) at (9.35,-4.1) {$C$};
\draw[parent] (au.south) to[out=-155,in=140] (a.north west);
\draw[parent] (ad.south)--(a.north);
\draw[parent] (cu.east) to[out=5,in=90] (c2.north);
\draw[parent] (cd.south)--(c1.north);
\draw[parent] (c1.south)--(cc.north west);
\draw[parent] (c2.south)--(cc.north east);
\draw[parent] (a.south)--(aa.north);
\draw[edge] (start.east)--node[tag,above] {$s_1$} (au.west);
\draw[edge] (start.east)--node[tag,below] {$s_1$} (ad.west);
\foreach \u/\v in {au/cu,ad/cd}{
  \draw[edge] (\u.east)--node[tag] {$x_2\ \xrightarrow{\ s_2\ }\ y_2$} (\v.west);
}
\draw[edge] (a.east)--node[tag] {$s_2$} (c1.west);
\draw[edge] (a.east) to[out=-25,in=-145] node[pos=.34,tag] {$s_2$} (c2.south);
\draw[edge] (aa.east)--node[tag] {$x_2\ \xrightarrow{\ s_2\ }\ y_2$} (cc.west);
\foreach \v in {au,ad,a,aa,start}
  \fill[rust] (\v.east) circle[radius=2pt];
\node[anchor=north, text=rust] at (start.south) {$x_1$};
\node[anchor=east,text=ink,font=\footnotesize,align=right] at (3.53,-2.15)
 {one embedded\\exit cap};
\node[anchor=east,text=ink,font=\footnotesize,align=right] at (3.53,-4.1)
 {one oriented\\edge};
\end{tikzpicture}
\caption{Two realizations of the same exits, with selected incidences
shown. Dashed arrows go to parents. At depth $N-1$ the two $x_2$
caps descend to one embedded cap of $A$, so they are disjoint.
The edges out of that cap can still reach different branches.
At depth $N-2$ they project to a single edge, fixing $s_2$,
$y_2$ and the next common ancestor $C$.}
\label{fig:parents}
\end{figure}

\section{Moving the base through a branch}\label{sec:turn}

Throughout this section we impose the inductive conditions of
\sect{subsec:contract}. The cap--cap points form the diagram.
We move the base--cap points, leaving all existing base double
points untouched.

\subsection{A transverse sphere with a prescribed exit}\label{subsec:sphere}

Let $C,D$ be distinct caps in one dyadic branch, the input and
exit, respectively. The following description of the construction
in \cite[\S\S1.4, 2.2]{KQ} specifies which parts of a transverse
sphere can meet another sheet. First work in the unplumbed model.
There is an embedded framed sphere $T(C,D)$ meeting $C$ at one
point near its attaching circle and otherwise missing the complex.
Away from a small neighbourhood of the body it uses only parallel
copies of $D$. We call the prescribed point on $C$ the
\emph{meridional point}.

To recall the construction, let $H_C,H_D$ be the dual subgropes
where the routes to $C,D$ separate. Write $L$ for the surface
supporting the pair and $A$ for the bottom stage of $H_C$, possibly
$C$ itself. Take the normal circle bundle of $L$ over a close
parallel in $L$ of the attaching curve of $H_D$. The resulting
torus meets $A$ once near its attaching curve. Its two compressing
pieces in the tight transverse grope are a normal fibre disc of
$L$ and a parallel of $H_D$. Discard the normal disc, which would
hit $L$, and compress using the $H_D$ side, always contracting
towards $D$. This produces a sphere $T_A$ transverse to $A$. It
uses only parallels of $D$ at cap level. The torus and contractions
can be taken arbitrarily close to the indicated stages.

If $A=C$, take $T_A$. Otherwise take a small normal $2$-sphere
to the attaching circle of $C$ at a point away from its dual
curve. It meets $C$ once and the surface supporting $C$ twice.
Push the latter points down through $H_C$ until they reach $A$.
At each descent a finger passing the attaching curve gives two
points on the lower stage \cite[\S2.5]{FQ}. Tube these points off
$A$ into separate parallels of $T_A$. The result is $T(C,D)$.
The paths on the intermediate stages avoid the higher attaching
curves, whose complement is connected. In the model this construction
bounds a $3$-ball as in \cite[\S2.2]{KQ}, so the sphere admits
disjoint parallels. Only one of the two dual subgropes supplies
the cap copies. This avoids using simultaneously the two transverse
gropes of a dual pair, which intersect \cite[\S1.4]{KQ}.

Now pass to $X$, using product charts for the \emph{current}
cap--cap points as in Lemma~\ref{lem:round}. Inside those charts
the sphere uses only parallels of $D$. If $D$ is embedded, these
are all on one side of each plumbing and have distinct normal
coordinates. Elsewhere the model neighbourhood of the surviving
branches and their attaching collars is embedded. Thus the sphere
is embedded in this case, and the differential carries its model
framing to $X$.

The sphere is transverse to $C$ at the meridional point, but
in $X$ the parallels of $D$ may give further intersections with
$C$ itself. In the tubing below we use the one prescribed local
intersection and keep track of all the others.

\newpage
\subsection{Simultaneous transfer}\label{subsec:batch}

Suppose every base--cap point is on one of a collection of input caps $C_B$, one per active
branch $B$. In each such branch prescribe an exit $D_B\ne C_B$.
Assume the input caps are embedded, and the exits are embedded
and mutually disjoint in their interiors. Here and below, an
intersection with a cap means an intersection in its interior.

\begin{lemma}[Transfer]\label{lem:transfer}
There is a modification of $W$, keeping its genus and its old
double points with their labels, that removes all the specified
base--cap points and creates no base double points. For each removed
point on $C_B$ of label $b$, the new base--cap points arising from
it are parallel copies of the intersections of $D_B$ with the
caps. An intersection from $D_B$ to $E$ of label $s$ gives points
on $E$ of label $bs$. The cap diagram and the lift on the unchanged
part of the parametrizing complex are preserved.
\end{lemma}

\begin{proof}
For every point $p\in W\cap C_B$ use a separate parallel
$T_p$ of $T(C_B,D_B)$, with meridional point $q_p$. A tube
along $C_B$ between $p$ and $q_p$ sums $W$ with $T_p$ and removes
both points of intersection with $C_B$. We detail the disjointness
and the lift of these sums.

\smallskip\noindent
\emph{Before tubing.}
Every $D_B$ misses the old $W$ in its interior. Indeed, all
base--cap points are on the specified inputs and there is only
one input in a given active branch. The body portions of the
spheres can be chosen disjoint from $W$. Near the base this is
the normal circle construction over the unchanged attaching
collars. Farther up, take the neighbourhoods small, since the
interiors of the body stages above the base miss $W$. At the input
take the meridional points in a collar disjoint from the finitely
many old intersections.

Within a branch we use disjoint parallels of just one embedded
framed sphere. Between different branches the body portions are
in disjoint neighbourhoods, using disjoint handle regions at
the bottom. Outside those neighbourhoods the spheres consist
of small parallels of exits. These can be chosen disjoint from
$W$ and from one another by the assumptions on the exits.
This also covers a return visit with input and exit interchanged.
The earlier sphere was punctured at its meridional point, and
only the part now in $W$ matters. Outside the standard attaching
neighbourhoods, the compact upper body pieces and the current
exits are disjoint from $W$. We can therefore work closer to
them than the sheets already inserted in $W$.

\smallskip\noindent
\emph{The tubes.}
In each input disc choose disjoint arcs from the points $p$ to
the corresponding $q_p$. Avoid all other marked points, including
cap intersections and all intersections with the new spheres
except the designated endpoints. These choices can be made
successively, since a union of disjoint arcs with endpoints in
the interior of a disc does not disconnect it. Arcs on different
inputs avoid one another because they miss the cap double points.

Use product charts at the two ends of an arc in which the base
patch at $p$ and the sphere patch at $q_p$ are normal discs to
$C_B$. Delete the interiors of these discs and insert the normal
circle bundle along the arc, smoothing at the ends. This is the usual tubing off a
transverse intersection \cite[\S1.9]{FQ}. The interiors of the
arcs miss all the sheets except the supporting input, and the
tube itself misses that input. Sufficiently small radii therefore
give disjoint tubes with no extra intersections. Orient each
sphere as needed for the sum. Each sum replaces a disc of $W$
by a disc. No part of the cap complex is moved.

The only intersections left to count come from the exit
parallels. If an exit met an input, even its own input, the
corresponding points on the sphere were avoided by the arcs.
They survive as \emph{new} base--cap points for the next step.
Only the meridional points were used to remove the old ones.
Figure~\ref{fig:tubes} illustrates this distinction on the input
disc.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  track/.style={line width=1pt,draw=sea},
  old/.style={circle,fill=ink,inner sep=2.25pt},
  mer/.style={circle,draw=ink,fill=white,thick,inner sep=2pt},
  newpt/.style={rectangle,draw=rust,fill=rust,inner sep=1.75pt}]
\foreach \x in {0,6.8}{
  \begin{scope}[shift={(\x,0)}]
  \draw[ink,thick,fill=ink!2] (0,0) ellipse (2.62 and 1.28);
  \node[text=ink] at (-2,0) {$C_B$};
  \draw[rust,thick] (-.36,-.18)--(-.14,.04) (-.36,.04)--(-.14,-.18);
  \foreach \a/\b in {-.54/.2,-.09/.24,-.43/-.4,.02/-.32}
    \node[newpt] at (\a,\b) {};
  \end{scope}
}
\draw[track] (-1.31,.12) .. controls (-1.08,.93) and (.71,.66) .. (2,.48);
\draw[track] (-1.03,-.28) .. controls (-.75,-.97) and (.97,-.84) .. (2.05,-.38);
\node[old,label=above:$p_1$] at (-1.31,.12) {};
\node[old,label=below:$p_2$] at (-1.03,-.28) {};
\node[mer,label=above left:$q_1$] at (2,.48) {};
\node[mer,label=below left:$q_2$] at (2.05,-.38) {};
\node at (3.4,0) {$\longrightarrow$};
\draw[-Latex,rust,thin] (7.64,.16) -- (6.88,.24);
\node[align=center,text=rust,font=\footnotesize] at (8.24,.15) {new\\hits};
\node[font=\footnotesize] at (0,-1.6) {Tubing arcs on the input};
\node[font=\footnotesize] at (6.8,-1.6) {After both sums};
\end{tikzpicture}
\caption{A transfer when $D_B$ meets $C_B$. The cross is an unchanged
cap--cap point. The squares are hits by exit parallels, shown
schematically. The tubes remove the old base points $p_i$ and
the meridional points $q_i$. The squares become the new intersections
of the base with this input.}
\label{fig:tubes}
\end{figure}

\smallskip\noindent
\emph{The product.}
At $p$ the lift of $W$ meets the $b$-translate of the preferred
lift of $C_B$, by \eqref{eq:sheets}. Lift the tube along that
translate. It joins to the $b$-translate of the model lift of
$T_p$ at $q_p$. In this sphere the route to each parallel of
$D_B$ stays in the model, and hence reaches that same translate
of the exit. Let $z_D,z_E$ be the two preimages at a plumbing from $D_B$ to
$E$ of label $s$. We have
\begin{equation}\label{eq:product}
           b\,\lift f(z_D)=b\bigl(s\,\lift f(z_E)\bigr)
                            =(bs)\,\lift f(z_E).
\end{equation}
The same deck transformation identifies the lifts at the nearby
intersection of a parallel with $E$, since the plumbing chart is
evenly covered. Thus the new label is $bs$. The lift on
the rest of $W$ was never changed, so all old base double point
labels are retained. The tubes and punctured spheres miss the
upper body and preserve the attaching collars. This restores
all three inductive conditions.
\end{proof}

\subsection{Ending a transfer}\label{subsec:end}

\begin{lemma}[Final push-down]\label{lem:down}
If every base--cap point has label one, the base can be made
disjoint from all cap interiors at the cost of base double points
of label one. This preserves the genus, the earlier base double
points and their labels, and the cap diagram.
\end{lemma}

\begin{proof}
Use the push-down of \cite[\S2.5]{FQ}, as in
\cite[\S4.2]{KQ}. From a point on a cap, run a finger of the
base sheet along the cap to its attaching circle and past the
circle. This removes the point and creates two intersections with
the surface below. Repeat on that surface until the lower surface
is the base. For a cap at address length $k$, one original point
gives $2^k$ terminal intersections.

At each stage the complement of the higher attaching curves
is connected. Run disjoint arcs in this complement from the
points to distinct points of a boundary interval, avoiding other
intersections. Choose the interval away from the dual curve on
the stage below. Use narrow tracks along these arcs. At the
bottom the moving and stationary sheets belong to the same
surface. The fingers meet its standard collar in pairs off the
attaching curve, away from old double points. A smaller collar
remains standard for future contractions.

In the cover the moving sheet starts on the preferred lift of
the cap at the point being pushed. The track follows this lift
to the next stage, where both hits are on the preferred lift.
Induction down the stages gives coincidence with the lifted
stationary sheet at the base. Thus every new base double point
has label one. The finger moves leave the lift fixed away from
the tracks.
\end{proof}

\section{Elimination and the proof of goodness}\label{sec:finish}

We adapt the branch elimination of \cite[\S4.2]{KQ} by contracting
only the initial branch. In particular, when a transfer clears an
input cap of its old base intersections, that cap can still meet
\emph{other caps}.

\begin{proposition}[Elimination along a walk]\label{prop:eliminate}
Suppose the base satisfies the inductive conditions of
\sect{subsec:contract} and the branches survive from a preparation
to depth $N$ as in \sect{sec:split}.
Suppose there are no base--cap points and all base double points
have label one. If the current
diagram contains a turning walk of length $m\le N$ and label one,
its initial branch can be removed, lowering the genus by one and
restoring these conditions. The new cap diagram is obtained by
deleting that branch and its incident edges.
\end{proposition}

\begin{proof}
Write the walk as
\begin{equation}\label{eq:list}
 B_{i-1}\xrightarrow[x_i,\,y_i]{s_i} B_i
 \quad (1\le i\le m), \qquad
 b_j=s_1\cdots s_j \quad (1\le j\le m).
\end{equation}
Here $x_i$ is the exit at $B_{i-1}$ and $y_i$ the arrival at
$B_i$. We have $x_{j+1}\ne y_j$ for $1\le j<m$, and $b_m=1$.
For all prefixes of \eqref{eq:list} use the diagram as it was
immediately before contracting $B_0$.

Contract $B_0$ across $x_1$. This cap is embedded, so the new
intersections are only base--cap points, as in
\sect{subsec:contract}. By Proposition~\ref{prop:common} they
all have label $s_1$ and lie on surviving caps of address $y_1$.
In particular, an edge back into $B_0$ contributes nothing.

After step $j$ we maintain the following assertion.
\begin{quote}\itshape
Every base--cap point has label $b_j$ and lies on the $y_j$ cap
of a surviving branch reached by some realization from $B_0$ of
the exits $x_1,\ldots,x_j$. No new base double point has yet
been made.
\end{quote}
If there are no base--cap points, stop. Otherwise each active
branch has a single input cap, however many realizations reached it.

Suppose $j<m$. In each branch with current points take $y_j$
as input and $x_{j+1}$ as exit. By Proposition~\ref{prop:common}
all these exits exist and are mutually disjoint. The turning
condition makes them different from the inputs. Lemma~\ref{lem:transfer}
applies to all current points. Each new point extends its
predecessor's realization by one edge out of $x_{j+1}$, arriving
at $y_{j+1}$ with label $b_j s_{j+1}=b_{j+1}$ by
\eqref{eq:product}. An exit with no surviving incidences gives
no points. This proves the induction.

Even if the walk returns to the deleted branch $B_0$, its
original list still governs every surviving realization.
All other branches remain in place. On a return visit the
transfer uses only the \emph{current} intersections of the base.
For instance, if an exit meets the input of its own branch
as in Figure~\ref{fig:tubes}, the new points on that input
have advanced one step in the list, even though they have
remained in the same branch. Their label has acquired the same
right factor as that of every other point made in this step.

Finally $b_m=1$ permits the push-down of Lemma~\ref{lem:down}.
Only the initial contraction has changed the diagram or genus.
The conditions of \sect{subsec:contract} hold again, so the
remaining branches are ready for a new application of the
finite alternative.
\end{proof}

\newpage
\subsection{The boundary framing}\label{subsec:framing}

It suffices to check the final disc in the original thickening.

\begin{lemma}\label{lem:framing}
A smooth generic immersed disc in $X$ agreeing with the model disc on
the attaching collar can be made to induce the prescribed framing
by adding local double points with trivial double point loops.
\end{lemma}

\begin{proof}
The thickening $X$ has the homotopy type of a graph. Indeed, its
spine is obtained from the contractible unplumbed capped model
by identifying the two preimages at each of finitely many cap
double points \cite[pp.~513--514]{FT}. Equivalently, join each
pair by a new interval and then collapse these disjoint intervals.
Collapsing the original contractible complex instead gives a
bouquet of circles. In particular $\pi_2 X=0$.

Let $f_0$ be a reference disc obtained by total contraction in
the original model, followed by the plumbing map. It has the
product boundary framing by \cite[\S\S1.2--1.3]{KQ}. As
$\pi_2 X=0$, the given disc $f$ is homotopic to $f_0$ relative
to the collar. Thus their normal bundles are stably isomorphic
relative to the collar. Indeed, adding $TD^2$ gives $f^*TX$ and
$f_0^*TX$, identified relative to the collar by the homotopy.
Choose the orientations of the two normal bundles over the discs
using the common boundary framing. Glue the bundles along the
boundary. The plane bundle over $S^2$ is stably trivial, so its
clutching degree,
the difference of the relative Euler numbers, is even.

The relative Euler number of $f$ is therefore even. A local cusp
homotopy of either sign changes it by $2$ or $-2$ and introduces
one double point \cite[\S\S1.3, 1.6--1.7]{FQ}, \cite[Remark~6.3]{PRT}.
Use small balls meeting only an embedded patch of the disc.
The new loop is trivial already in $\pi_1 X$ and old double point
loops are unchanged. Repeating until the Euler number is zero
extends the prescribed boundary framing over the disc.
\end{proof}

\subsection{Completing the construction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the original set $S$ from \sect{subsec:labels}. Choose $F$
satisfying \eqref{eq:overlap} by amenability and set $N=\abs F$.
Form $\D_0$ and perform $N$ rounds of splitting as in
\sect{sec:split}. The base is embedded and disjoint from cap
interiors, and the diagram has labels in $S$ and at least three
ports at every vertex.

While a handle remains, apply Theorem~\ref{thm:alternative} to the
current diagram. An independent choice ends the construction by
Lemma~\ref{lem:independent}. Otherwise Proposition~\ref{prop:eliminate}
removes one handle. It leaves the surviving diagram prepared to
the same depth by Proposition~\ref{prop:common}, with all base
double point labels trivial and no base--cap points. No further
splitting is needed.

The finite genus strictly decreases. The base stays connected
and orientable with one boundary component, so it ends as an
immersed disc. By \eqref{eq:sheets} all double point loops lie in
$\ker\phi$. The attaching collar is unchanged, so
Lemma~\ref{lem:framing} gives the required framing. In fact the
lift of the final disc factors through its image, since it agrees
at each identified pair of points. Thus every loop in the image
of the disc maps trivially under $\phi$.
\end{proof}

\clearpage
\section{Consequences for topological four-manifolds}\label{sec:consequences}

To pass from the immersed disc of Theorem~\ref{thm:main} to
locally flat embeddings we use Powell--Ray--Teichner \cite{PRT}.
Their formulation keeps track of the geometric duals needed in
surgery. We recall the conventions for a connected topological
four-manifold $M$, possibly nonorientable or noncompact. With
$\pi=\pi_1 M$ and orientation character $w$, the equivariant
intersection pairing and reduced self-intersection invariant take
the form
\[
\begin{aligned}
 \lambda&\colon H_2(M,\partial M;\Z[\pi])\times H_2(M;\Z[\pi])
                  \longrightarrow\Z[\pi],\\
 \widetilde\mu&\colon \pi_2 M \longrightarrow
 \Z[\pi]/\langle 1,\,g-w(g)g^{-1}\ (g\in\pi)\rangle_{\Z}.
\end{aligned}
\]
We use based maps with the conventions of \cite[\S\S1.1, 1.3]{PRT}.
For two spheres the first input to $\lambda$ is taken to relative
homology.

\begin{corollary}[Disc embedding]\label{cor:disc}
Let $M$ be a connected topological four-manifold with amenable
fundamental group. Let $f_1,\ldots,f_k\colon(D^2,S^1)\to(M,\partial M)$
be continuous maps whose boundary restrictions together form a
locally flat embedding. Suppose there are sphere maps $g_i\colon
S^2\to M$ satisfying, for all $i,j$,
\[
 \lambda(f_i,g_j)=\delta_{ij},\qquad
 \lambda(g_i,g_j)=0,\qquad \widetilde\mu(g_i)=0 .
\]
The given boundary link bounds disjoint locally flat embedded
discs $\bar f_i$ with framed generically immersed spheres $\bar g_i$
homotopic to the respective $g_i$. Each $\bar g_i$ meets $\bar f_i$
transversely once and misses the other discs. For each generically
immersed $f_i$ the boundary framing it induces can be retained.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} verifies the group hypothesis of
\cite[Theorem~A]{PRT}. More explicitly, the homomorphisms needed in
the passage from capped gropes to towers are induced by mapping
their top stages into the ambient manifold
\cite[\S4]{PRT}. This is why the target of $\phi$ in
Theorem~\ref{thm:main} is prescribed independently of the grope.
\end{proof}

For surgery one needs embedded spheres representing given homotopy
classes. We record the framed case.

\begin{corollary}[Spheres for surgery]\label{cor:sphere}
Suppose $\pi_1 M$ is amenable. Let $a_1,\ldots,a_k$ and
$c_1,\ldots,c_k$ in $\pi_2 M$ satisfy
\[
 \lambda(a_i,c_j)=\delta_{ij},\qquad
 \lambda(a_i,a_j)=0,\qquad
 \widetilde\mu(a_i)=0,\qquad w_2(c_i)=0
\]
for all $i,j$, where $w_2(c)$ is the evaluation of $w_2(M)$ on
the sphere. The $a_i$ are represented by disjoint locally flat
framed embedded spheres with framed generically immersed geometric
duals representing the $c_i$. Surgery on these embedded spheres
preserves the fundamental group.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main} and \cite[Theorem~B]{PRT}. The
normal Euler number of each embedded sphere is zero by
$\lambda(a_i,a_i)=0$, so it can be framed. Each meridian bounds
a disc in the exterior given by puncturing the corresponding dual
sphere. By van Kampen, restoring the $S^2\times D^2$ neighbourhoods
kills only the normal closure of these meridians and thus leaves
the fundamental group unchanged. Gluing in $D^3\times S^1$
instead also leaves it unchanged, since each boundary inclusion
$S^2\times S^1\hookrightarrow D^3\times S^1$ induces an
isomorphism on $\pi_1$.
\end{proof}

\begin{corollary}\label{cor:surgery}
For a closed connected topological four-manifold with amenable
fundamental group the topological surgery sequence is exact at
the structure set and the normal invariants, with the surgery
group action of \cite[\S11.3]{FQ}. Every compact topological
five-dimensional $s$-cobordism with amenable fundamental group
admits a topological product structure.
\end{corollary}

\begin{proof}
Apply \cite[Theorems~11.3A and~7.1A]{FQ} using
Theorem~\ref{thm:main}. For the sphere embedding step with
geometric duals see \cite[Theorem~B and Remark~2.2]{PRT}.
\end{proof}

\end{document}